\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=0.95in,vmargin=0.9in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{hyperref}

\definecolor{linkblue}{HTML}{174273}
\hypersetup{colorlinks=true,allcolors=linkblue,
  pdftitle={Real corank-one projection monoids},pdfauthor={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\adj}{adj}
\newcommand{\R}{\mathbb R}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\NC}{\mathrm{NC}}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\title{Real corank-one projection monoids}
\author{}
\date{Source: \href{https://github.com/egilburg/aimath}{\nolinkurl{github.com/egilburg/aimath}}\\[0.6em]
      \small Revision r6 \(\cdot\) 20 December 2026 \(\cdot\) \href{https://github.com/egilburg/aimath/tree/real_corank_one_projection_monoids-r6/real_corank_one_projection_monoids}{Archived edition}}
\begin{document}
\maketitle

\newcommand{\ReportLeanVerified}{}
\section{Document status and AI disclosure}
This report is an AI-generated mathematical artifact maintained for readable
exposition, inspection, and reproducibility. It is not an academic manuscript.
The original mathematical contributions presented here were produced by AI;
established results are credited to their cited sources. GPT 6.2 Astra and
Gemini Neon jointly performed the mathematical review of the report.

The report does not claim mathematical authorship, academic credit,
subject-matter expertise, peer review, or independent expert validation.
It should be assessed from its arguments, cited literature, and accompanying
verification evidence rather than treated as guaranteed correct, complete,
original, significant, or novel.
\ifdefined\ReportLeanVerified
Lean verification establishes only the encoded propositions from their encoded
assumptions in the recorded environment; it does not by itself verify the prose,
interpretation, literature coverage, novelty, or significance.
\else
The mathematical claims have not been formalized in Lean or otherwise
machine-verified beyond LLM review.
\fi

\begin{abstract}
Let a finite monoid of real \(d\times d\) matrices be generated by
corank-one projections. If its minimum rank is \(s\), the shortest
word attaining \(s\) in the supplied alphabet has length \(d-s\).
In the irreducible case the monoid is, up to duality, equivalent to
a submonoid of Fayers's \(\A_d\) or \(\B_d^2\), extending the
three-dimensional result to all \(d\). The proof shows that the
bipartite graph recording transverse kernels and images has a side
of degree at most two. A tree in that graph yields an optimal word.
For rational generators of a finite monoid it can be found in
uniform \(\NC^2\).
The same complexity suffices to test irreducibility and to decide
finiteness in the irreducible case.
\end{abstract}

\noindent\textbf{MSC 2020.} 20M20, 15A23, 68Q10.\\
\textbf{Keywords.} Projection monoids, minimum rank, parallel algorithms.

\section{Introduction and results}

Multiplication by a corank-one projection lowers rank by at most
one. Reaching rank \(s\) in dimension \(d\) thus takes at least
\(d-s\) letters. Finiteness yields a word that attains this limit,
with every step lowering rank. This treats word length in a
prescribed alphabet, complementing the unrestricted idempotent
factorization results of Erd\H{o}s and Dawlings \cite{Erdos,Dawlings}.

A projection is an idempotent linear map. It need not be orthogonal.
Words are read in application order, and the empty word acts as the
identity. The hypothesis of finiteness concerns the whole generated
monoid. There is no bound on the size of the supplied alphabet.

\begin{theorem}\label{thm:main}
Let \(S\) be a finite monoid on \(\R^d\), \(d\ge1\), generated by
corank-one projections, with identities allowed in the alphabet.
Put \(s=\min_{M\in S}\rk M\).
\begin{enumerate}
\item A shortest supplied word attaining rank \(s\) has length \(d-s\).
For every \(s\le t\le d\) there is an idempotent of rank \(t\)
represented by a word of length \(d-t\), and this length is optimal.
\item If the action is irreducible, then \(S\) or its dual is
equivalent to a submonoid of \(\A_d\) or \(\B_d^2\) in Fayers's notation.
\item For explicitly supplied rational projections with the promise
that \(S\) is finite, deterministic logspace-uniform Boolean
\(\NC^2\) circuits output \(s\) and an optimal word as a list of
input-letter indices. Without a finiteness promise, the same
complexity suffices to decide irreducibility and to decide finiteness
on the inputs found irreducible.
\end{enumerate}
\end{theorem}

Define \(\A_d\) on the sum-zero hyperplane of \(\R^{d+1}\).
Its generators send a coordinate vector \(e_i\) to \(e_j\) for
\(i\ne j\), fixing the other vectors before restriction.
On \(\R^d\), \(\B_d^2\) is generated by maps sending \(e_i\) to
\(0\) or \(\pm e_j\) for \(j\ne i\), fixing the others.
These coordinate maps preserve finite spanning sets in their ambient
spaces, so both models are finite.

Fayers proves the real containment in dimensions two and three
\cite[Sections 4--5]{Fayers}.
His completion theorem for finite irreducible projection monoids
supplies the projection onto any occurring image hyperplane along
any occurring kernel line transverse to it \cite[Theorem 2.2]{Fayers}.
The new structural step is a restriction on the transverse graph.
Its proof is local, and its word-length consequence uses only edges
present in the supplied alphabet.

The transfers defining \(\A_d\) come from the arc generators of a
digraph on \(d+1\) coordinates \cite{CCGM,EGM}. A transformation of
rank \(t\) has linear rank \(t-1\) on the sum-zero hyperplane, since
differences of its image coordinates span its image there. Each sink
strong component of the digraph contributes at least one image
coordinate. Choose one root per sink and choose for every other
vertex an outgoing step toward a root, in a shortest-path forest.
Applying these transfers from leaves to roots reaches the minimum
transformation rank \(t\) in \(d+1-t\) letters. For the complete
digraph, Howie and Iwahori give the exact length for each prescribed
singular transformation \cite[Theorem 1.1]{CCGM}. Cameron et al. give
the forest length for a prescribed attainable constant map on a
general digraph \cite[Lemma 2.1]{CCGM}.

The shortest length in Theorem~\ref{thm:main} is the
\emph{minimum-rank diameter}, in the terminology of
Kiefer and Ryzhikov \cite[Section 7]{KRsize}, with the empty word
allowed for the identity.
Kiefer and Ryzhikov study minimum-rank computation for finite zero--one
matrix monoids \cite{KR25,KR26}. Here the algorithm outputs a shortest
literal word on rational projection generators.

\section{The signed transverse graph}

In dimension one the possible monoids are \(\{I\}\) and \(\{I,0\}\),
both contained in \(\B_1^2\). Work now with a nontrivial irreducible
action of dimension at least two. Write
\[
  P_{u,f}=I-\frac{u f}{f(u)}
\]
for the projection with kernel \(\R u\) and image \(\ker f\), defined
when \(f(u)\ne0\). Use one vertex for each kernel line and each image
hyperplane occurring among the letters, and put an edge at each
transverse pair. Fayers's completion theorem puts \(P_{u,f}\) in \(S\)
at every edge. The graph is connected. Indeed, the span of the kernel
lines of any component is invariant under all the letters, since
rows of other components vanish on it. A kernel line in another
component is outside that span, as one of its own rows detects it.

Choose signed representatives as follows. The adjugates of \(S\)
form a finite monoid since \(\adj(AB)=\adj(B)\adj(A)\).
For a generator \(P\), \(\adj(P)=I-P\) is a rank-one idempotent.
The adjugate action is irreducible because the complements of the
generators have the same invariant subspaces as the generators.
Fix a rank-one member \(u_0 f_0\) with \(f_0(u_0)=1\).
The column orbit of \(u_0\) and the row orbit of \(f_0\) both span
their spaces. Multiplying a column by a rank-one complement with
the required image gives a nonzero representative \(u\) for that
kernel line, taken from the column orbit. The dual argument gives
each hyperplane a representative \(f\) in the row orbit.
For adjugate-monoid elements
\(X,Y\), the pairing \(f_0 Y X u_0\) is the scalar of the rank-one
corner
\[
  (u_0 f_0)Y X(u_0 f_0)=(f_0 Y X u_0)u_0 f_0.
\]
Its powers are finite, so the scalar is \(0,1\), or \(-1\).
Thus every contact \(f(u)\) is in \(\{0,\pm1\}\).
Over the complex numbers the same argument allows roots of unity.
The signed contacts over \(\R\) force the branching contradictions
below and give the integral lattice used for reduction modulo two.
Fayers's two-dimensional complex list already includes further types
\cite[Section 4]{Fayers}.

\begin{lemma}\label{lem:sparse}
All vertices of degree at least three lie on one side of the
transverse graph.
\end{lemma}

\begin{proof}
We first record a restriction that also applies to finite systems
obtained by restriction to a subspace. A \(2\times2\) contact square
with all four entries nonzero, two nonproportional column vectors,
and two nonproportional rows has nonzero determinant. The product of
the projections at its two diagonal entries fixes exactly the common
kernel of the two rows. The two updates occur in independent line directions, so
both updates must vanish at a fixed vector. The quotient by the span
of the two lines is pointwise fixed by the product. A vanishing
contact determinant gives a nonzero fixed vector in that span.
Then eigenvalue \(1\) would have algebraic multiplicity at least
\(d-1\) and geometric multiplicity \(d-2\). A matrix with finitely many
powers satisfies \(X^{a+b}=X^a\) for some \(a\ge0,b>0\).
The polynomial \(x^a(x^b-1)\) has a simple root at \(1\), so this
eigenvalue is semisimple, yielding a contradiction.

\medskip
\noindent\textbf{Adjacent high-degree vertices.}
Suppose a row \(f\) and a line \(u\) are adjacent and each has at
least two other neighbors. Choose those lines \(v_1,v_2\) and rows
\(g_1,g_2\). By changing signs, the five contacts incident with
\(f\) or \(u\) can be made \(1\). The square restriction forces
every nonzero entry \(g_i(v_j)\) to be \(-1\). At most one can
occur in any row or column of the outside \(2\times2\) square.
After reindexing, the three possibilities, with rows \(f,g_1,g_2\)
and columns \(u,v_1,v_2\), are
\[
  \begin{pmatrix}1&1&1\\1&-1&0\\1&0&-1\end{pmatrix},
  \qquad
  \begin{pmatrix}1&1&1\\1&-1&0\\1&0&0\end{pmatrix},
  \qquad
  \begin{pmatrix}1&1&1\\1&0&0\\1&0&0\end{pmatrix}.
\]
For the first two tables the three lines form a basis of their
invariant span, by the nonzero determinant. In coordinates
\((a,b,c)\) on this span, the first table gives the successive
projections \(b\leftarrow a,\ c\leftarrow a,\ a\leftarrow-b-c\).
Repeating their product multiplies the \(a\)-coordinate by \(-2\).
The second gives \(a\leftarrow b,\ c\leftarrow-a-b,\ a\leftarrow0,\
b\leftarrow-a-c\), whose product multiplies the \(b\)-coordinate by
\(2\). Each update uses a displayed nonzero contact. Either sequence
contradicts finiteness.

For the third table put \(Q=P_{u,f}\). On \(\ker f\) the word
that applies \(P_{u,g_i}\) and then \(P_{v_j,f}\) acts as
\(x\mapsto x+(v_j-u)g_i(x)\). It is the projection at the line
\(Qv_j=v_j-u\) and the row \(g_i|_{\ker f}\). The two new lines
are independent, since testing a dependence among \(u,v_1,v_2\)
against \(g_1\) kills the coefficient of \(u\). The new rows are
independent, since any combination of \(g_1,g_2\) proportional to
\(f\) vanishes on \(v_1\), where \(f(v_1)=1\).
All four new contacts are \(-1\).
Their projections are restrictions of physical words preserving
\(\ker f\), so their powers are finite. This contradicts the square
restriction.

\medskip
\noindent\textbf{A shortest path.}
If high-degree vertices occur on both sides, choose a closest such
pair \(f,u\) and a shortest path between them. The path has no chord,
and each interior vertex has degree two by minimality. In addition
to the path, keep two outside neighbors \(v_1,v_2\) of \(f\) and
\(g_1,g_2\) of \(u\). At each stage the retained contacts are signed
units or zero. Each edge has an available projection realized by a
word preserving the current subspace. The path is still induced, its
interior vertices have degree two, and the two outside neighbors
remain at each end. The three lines and three rows in the endpoint
stars remain pairwise nonproportional on their respective sides.

For a path of length greater than one, the first interior line \(b\)
and the next row \(h\) have just two other neighbors in total, namely
\(f\) and the next line \(v\).

Set \(Q=P_{b,h}\), remove \(b,h\), and pass to \(\ker h\).
A surviving line \(z\) becomes \(Qz\) and a surviving row \(g\)
becomes its restriction. Its new contact is
\[
  g(Qz)=g(z)-g(b)h(z)/h(b).
\]
An old surviving edge keeps its value, since the only potentially
changed entry joins \(f\) to \(v\), a missing edge by chordlessness.
On an old edge the new projection is \(QP_{z,g}Q\) restricted to
\(\ker h\), since its update subtracts \(Qz\,g(x)/g(z)\) there.
The new edge joins \(f\) to \(Qv\) and has contact
\(-f(b)h(v)/h(b)=\pm1\). For \(x\in\ker h\),
\[
 P_{v,h}P_{b,f}x
 =x+\left(\frac{h(b)}{h(v)}v-b\right)\frac{f(x)}{f(b)}
 =x-Qv\,\frac{f(x)}{f(Qv)}.
\]
Thus the new edge also comes from a word preserving the subspace.
The only change to the retained graph apart from deleting \(b,h\)
is adding this edge. It shortens the induced path by two, keeps its
interior degrees, and preserves the four outside edges.

Repeat from the \(f\)-end until \(f\) and \(u\) are adjacent.
Throughout, the two \(v_j\) are unchanged, since each eliminated
row annihilates them. The two \(g_i\) stay independent, since they
annihilate each eliminated line \(b\) and any combination lost
upon restriction would be proportional to \(h\), with \(h(b)\ne0\).
The original contacts \(f(v_j),g_i(u),g_i(v_j)\) are unchanged.
If the current \(f\) were proportional to one of the \(g_i\), their
pairings with \(v_1,v_2\) would give a vanishing transverse square
in the original system. If the current \(u\) were proportional to
one of the \(v_j\), the rows \(g_1,g_2\) would do the same.
These tests establish nonproportionality of the endpoint stars at
every stage. When the path has length one, its projected edges
give the adjacent high-degree case and the required contradiction.
\end{proof}

\section{A tree gives the exact length}

Dualize if needed so that every kernel line has degree one or two.
Write \(a\) for the number of rows. A degree-two column joins two
row vertices and a degree-one column attaches to one row. The
ordinary graph of the degree-two columns is connected. For the
contact table \(H=(f(u))_{f,u}\), reduction modulo two gives
\[
  k:=\rk_{\Ftwo}H=
  \begin{cases}
  a &\text{if there is a degree-one column},\\
  a-1 &\text{otherwise}.
  \end{cases}
\]
A relation among the rows has equal coefficients along every
two-point column. A one-point column forces its coefficient to zero.

Orient the bipartite graph from row to line on every edge and from
line to row on each supplied pair. Every edge has a directed return
path. To see this, realize its completed projection as a supplied
word. The first nonidentity letter has the prescribed kernel, the
last has the prescribed image, and every consecutive pair is
transverse because the product retains rank \(d-1\). This gives the
return path. In particular the oriented graph is strongly connected.
Every degree-one column has its sole pair supplied, since a completion
word beginning at that line has no other possible first letter.

Use an arc \(x\to y\) in the row graph when a degree-two column
joins \(x,y\) and the pair at \(y\) is supplied. This row digraph
is strongly connected by the bipartite return paths. Choose an outward
spanning tree, rooted at the row of a degree-one column if one
exists. Select the input projection at the child on each tree
column and, when present, the root's degree-one projection. The
result is \(k\) selected pairs. Their square contact subtable is
triangular with signed-unit diagonal when the rows and corresponding
columns are ordered from root to leaves. Each tree column has
entries only at its child and parent. Apply the projections from
leaves to root. On the span of the selected lines this kills their
coordinate coefficients in that order. Every update is in that span,
so the product acts as the identity on its quotient and has rank
exactly \(d-k\).

For the lower bound, the integer span \(\Lambda\) of all normalized
kernel vectors is a full invariant lattice. It spans the real space,
and evaluation by \(d\) independent signed rows embeds it into
\(\mathbb Z^d\). Invariance follows from the signed contact values
in the formula for \(P_{u,f}\). On \(\Lambda/2\Lambda\) the row
functionals have rank \(k\), because the kernel vectors generate
\(\Lambda\). Their common annihilator is fixed by every generator.
Every word therefore has rank at least \(d-k\) over \(\Ftwo\) on
the reduction, and hence at least \(d-k\) over \(\R\).
The tree attains the minimum \(s=d-k\) in \(k\) steps. Each letter
can lower rank by at most one, so this word is shortest.

\paragraph{The cyclic alphabet in \(\A_2\).}
In \(\A_2\), supply the cyclic transfers \(1\to2\), \(2\to3\) and
\(3\to1\). With coordinate rows \(f_i\) and \(u_{ij}=e_i-e_j\),
Figure~\ref{fig:cyclic} shows the transverse graph and one outward
row tree. Applying the tree letters from the leaves starts with
\(1\to2\) and ends with \(2\to3\), sending the sum-zero plane to zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  row vertex/.style={draw,circle,minimum size=17pt,inner sep=2pt},
  kernel vertex/.style={draw,rectangle,inner sep=3pt}
]
  \node[row vertex] (f1) at (0,1.10) {\(f_1\)};
  \node[kernel vertex] (u12) at (1.05,.55) {\(u_{12}\)};
  \node[row vertex] (f2) at (1.05,-.55) {\(f_2\)};
  \node[kernel vertex] (u23) at (0,-1.10) {\(u_{23}\)};
  \node[row vertex] (f3) at (-1.05,-.55) {\(f_3\)};
  \node[kernel vertex] (u31) at (-1.05,.55) {\(u_{31}\)};
  \draw (f1) -- (u12) -- (f2) -- (u23) -- (f3) -- (u31) -- (f1);

  \node[row vertex] (t3) at (2.60,0) {\(f_3\)};
  \node[row vertex] (t2) at (4.15,0) {\(f_2\)};
  \node[row vertex] (t1) at (5.70,0) {\(f_1\)};
  \draw[->] (t3) -- node[above] {\(u_{23}\)} (t2);
  \draw[->] (t2) -- node[above] {\(u_{12}\)} (t1);
\end{tikzpicture}
\caption{The transverse graph and an outward row tree for the cyclic
alphabet. Circles represent rows and rectangles represent kernel lines.}
\label{fig:cyclic}
\end{figure}

\paragraph{Classification.}
Embed the action into \(\R^a\) by the row evaluations. These rows
separate points by irreducibility. A real relation among them is
determined up to scale by any one coefficient, because two-point
columns propagate coefficients up to sign along the row graph.
Thus \(a=d\) or \(a=d+1\). If \(a=d\), a projection clears the
coordinate paired with its kernel line and, for a two-point column,
transfers it with a sign to the other coordinate. These are Fayers's
signed type-\(\B_d^2\) generators. If \(a=d+1\), the unique relation
has all coefficients nonzero of equal magnitude. Row sign changes
make them all one. The image is the sum-zero hyperplane and each
column has two opposite signs. The generators transfer coordinates
without signs, the type-\(\A_d\) generators \cite[\S3]{Fayers}.

\paragraph{Irreducible choices of coordinate generators.}
The identity-only action is irreducible in dimension one. For a
nonempty family of deviations \(u_i f_i\), irreducibility is
equivalent to column spanning, row separation, and strong connectivity
of \(j\to i\) for \(f_i(u_j)\ne0\). A nonzero invariant subspace
contains one column by separation and then all columns by reachability.
Conversely, a sink component in this graph spans an invariant subspace.
If another component exists, its rows annihilate that span, making it
proper. Spanning and separation follow from invariance of the column
span and common row kernel.

Call a coordinate active if a generator moves it. In either model
the transfer digraph on active coordinates must be strongly connected,
since letters at one source communicate and contact another active
source precisely by transfer to it. For \(\A_d\) this condition and
the following condition suffice. At most one coordinate is inactive,
and it receives a transfer if it exists. These requirements give
row separation and a connected difference-vector span. For \(\B_d^2\)
every coordinate must be active, and there must be a deletion or a
cycle of negative sign product in the underlying signed multigraph.
The sign of the transfer \(e_i\mapsto z e_j\) is \(z\), so a row
annihilating its deviation satisfies \(a_i=z a_j\).
A deletion or negative cycle forces the row to vanish by connectivity.
In their absence, propagation gives a nonzero annihilator.

\paragraph{Reducible actions and intermediate ranks.}
On a real composition series each rank-one idempotent \(I-P\)
is active on exactly one factor. The diagonal restrictions are
idempotents, their ranks equal their traces, and these traces sum
to one. At a split with invariant subspace \(U\), a letter active
above \(U\) fixes \(U\) pointwise, by the same trace argument.
Choose factor words using their active letters and concatenate in
application order from the top factor to the bottom. At a split,
the upper word has image containing \(U\). The lower word acts
as identity on the quotient, so it preserves the quotient image
rank and leaves intersection with \(U\) exactly the lower word's
image in \(U\). The ranks add, and every word has rank at least
the sum of the factor minima by triangularity. This realizes
\(d-s\) as the total length. A one-dimensional factor is immediate,
with either a zero letter or all letters acting as identity.

For a reducible example in \(\B_2^2\), supply the signed transfer
\(e_2\mapsto-e_1\) and the deletion \(e_1\mapsto0\).
The transfer kills the quotient by the invariant \(e_1\)-line.
The deletion then kills that line, giving a shortest zero word.

Every step of an optimal word drops rank by one. At such a step the
new kernel line lies in the previous image, so the new image is the
intersection of the previous image with the new letter's hyperplane.
Each prefix fixes its image pointwise, hence is idempotent. Its
length proves the intermediate-rank assertion. Duality reverses
words and preserves rank.

\section{Selecting the tree in parallel}

On rational input, factor each nonidentity complement \(I-P_i=u_i f_i\)
at a nonzero diagonal entry. Take \(u_i\) to be the pivot column and
\(f_i\) the pivot row divided by the pivot. Such an entry exists since
\(I-P_i\) has trace one. Form the contact array \(T_{ij}=f_i(u_j)\).
The supplied letters may have repeated rows or columns.

Use the directed graph on letters with arc \(i\to j\) for \(T_{ij}\ne0\).
For a source strongly connected component \(C\), put
\[
  W=\operatorname{span}\{u_i:i\in C\},\qquad
  Z=W\cap\bigcap_{i\in C}\ker f_i .
\]
Letters outside \(C\) fix \(W\) pointwise. Letters in \(C\) induce
identity on the quotient by \(W\) and fix \(Z\). The action on
\(W/Z\) is irreducible. A nonzero invariant subspace contains
one column by applying a rank-one deviation, and then all
columns by following the reversed contact arcs. The subarray
\(T[C,C]\) is the complete contact array on \(W/Z\). Proportionality
of its rows and columns identifies physical labels, since the
columns span and the rows separate points. On the quotient by
\(W\) the remaining contacts are unchanged. Thus recursively
removing source components gives the factors needed for the
rank calculation, with \(Z\) contributing only fixed directions.
As above, the quotient word is applied first and the local
word second. No explicit change of basis is needed to select the
letters.

Within each component, deduplicate proportional rows and columns,
use the sparse side, and construct the row digraph of supplied pairs.
Choose shortest-path trees with fixed index tie breaks. Decreasing
tree distance is an application order. When working in the dual
component, transpose the local array and reverse its output list.
Concatenate the component lists in reverse topological order.

For rational zero and proportionality tests, clear denominators.
The resulting sums and products have polynomially many integer
operands of polynomial bit length. Uniform iterated integer arithmetic
\cite{HAB} implements these tests within \(\NC^2\).
Boolean matrix powering supplies
reachability, component labels, and distances in uniform \(\NC^2\).
Predecessor-set sizes give a topological order of components,
with ties settled by indices. Parallel comparisons and prefix sums
arrange and concatenate the lists. These are a fixed number of
uniform \(\NC^2\) stages. The list uses exactly \(d-s\) original letters.
Subtracting its length from \(d\) gives the minimum rank.

\paragraph{Irreducibility and finiteness.}
The criterion in the preceding section also tests irreducibility
without a finiteness promise. Use reachability for the contact graph.
After clearing denominators, let \(U\) have the deviation columns and
let \(F\) have the deviation rows. Spanning and separation are the
nonsingularity tests for \(UU^{\mathsf T}\) and \(F^{\mathsf T}F\).
Integer determinant is a gap of logspace path counts \cite{AO}.
These counts can be obtained by repeated squaring of the polynomial-size
configuration matrices, using logarithmic-depth integer matrix
multiplication at each of \(O(\log n)\) steps for input length \(n\).
This gives logspace-uniform Boolean \(\NC^2\) including the rank tests.

For a nontrivial irreducible projection family, finiteness is
equivalent to a side of degree at most two in the deduplicated
transverse graph and a rescaling of its rows and columns to signed
unit contacts. Necessity was proved above. Sufficiency follows
from the coordinate embedding, which uses just those conditions
and irreducibility.

For rational input, set one vertex scale to one and propagate along
a spanning tree with \(s_f s_u |f(u)|=1\) on every tree edge.
The scales are alternating products of positive rational edge
weights along tree paths. Tree reachability identifies the path
edges and level parity gives the numerator and denominator.
Test the same equality on all edges. This uses the same reachability and
arithmetic stages in uniform \(\NC^2\). An identity-only family
is finite directly.

For reducible input, finite composition factors can coexist with an
infinite monoid. In dimension three take
\[
 P=\operatorname{diag}(1,0,1),\qquad
 Q=I-(e_1+e_2)(e_2^*+e_3^*),
\]
where \(e_j^*\) are coordinate functionals. Both are upper triangular
corank-one projections with diagonal \((1,0,1)\), so their actions on
the factors of the coordinate flag are finite. On
\(\operatorname{span}(e_1,e_3)\), the product \(PQP\) fixes \(e_1\)
and maps \(e_3\) to \(e_3-e_1\), giving infinitely many powers.
Finiteness of arbitrary rational matrix monoids is decidable in
\(\mathrm{PSPACE}\) \cite{AEGLSW}.

\paragraph{Lean verification.}
The \href{https://github.com/egilburg/aimath/tree/9653e484af5fdfe2a9a1664cb5acfdd392a33a11/real_corank_one_projection_monoids}{Lean~4.37.1 project} checks all three parts of
Theorem~\ref{thm:main} and Lemma~\ref{lem:sparse}.
The \href{https://github.com/egilburg/aimath/blob/9653e484af5fdfe2a9a1664cb5acfdd392a33a11/real_corank_one_projection_monoids/verification/CLAIM_MAP.md}{claim map} identifies the four declarations compared against the statement file.
The circuit formalization uses nonempty rational input lists.
The empty alphabet gives the identity monoid and the empty optimal word.
The \href{https://github.com/egilburg/aimath/blob/9653e484af5fdfe2a9a1664cb5acfdd392a33a11/real_corank_one_projection_monoids/README.md#build-and-verify}{build and audit guide} gives commands for a clean replay.

\end{document}